\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{ink}{RGB}{15,49,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The sharp genus bound in Tan's conjecture},
  pdfauthor={Yexu Xing},pdfsubject={Semistable fibrations over the complex projective line}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[proposition]{Example}
\newcommand{\Pone}{\mathbb P^1}
\newcommand{\OO}{\mathcal O}
\newcommand{\MC}{\operatorname{Mod}}
\newcommand{\eul}{\mathrm e}

\title{The sharp genus bound in Tan's conjecture}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\begin{abstract}
Let $f\colon X\to\mathbb P^1$ be a non-isotrivial relatively minimal semistable fibration of genus $g\ge2$ on a smooth complex projective surface. We prove that five singular fibres force $X$ to be rational and $g\le9$. In genus nine there is exactly one such fibration with five singular fibres, up to isomorphism and a change of base coordinate. It is stable. Together with Beauville's construction, this gives a minimum of five singular fibres in genus nine and six in every genus $g\ge10$. We bound the degrees of moving branch points in a double cover by comparing contact orders with the winding of a tangent frame. On rational surfaces we assign different weights to sections and fibre components in Langer's inequality to exclude trigonal pencils with five singular fibres in genus at least nine.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Tan proved that a non-isotrivial relatively minimal semistable fibration of genus at least two over the complex projective line has at least five singular fibres~\cite[Theorem~1]{Tan}. His conjecture, recorded by L\"u and Sun~\cite[Conjecture~1.1]{LS}, asserts that at least six are necessary in all sufficiently large genera. We prove that the largest genus admitting five singular fibres is nine.

We work over $\mathbb C$ and write $\Pone$ for the projective line. For a smooth connected projective curve $C$, we use $g(C)=\dim H^1(C,\OO_C)$. A fibration $f\colon X\to\Pone$ is a surjective morphism with connected fibres from a smooth connected projective surface. For $t\in\Pone$ let $X_t=X\times_{\Pone}\{t\}$ be the scheme fibre. Write $F$ for a general fibre, $g=g(F)$ for its genus and
\[
 S_f=\{t\in\Pone\mid X_t\text{ is singular}\},\qquad s=|S_f|.
\]

We call $f$ \emph{semistable} if every fibre is reduced and has at worst nodes. At a node $x$ we require $\widehat{\OO}_{X_t,x}\simeq\mathbb C[[u,v]]/(uv)$, allowing the two branches to belong to the same component. The fibration is \emph{relatively minimal} if no fibre contains a smooth rational curve of self-intersection $-1$. In~\cite[p.~1]{CMZ} semistability includes relative minimality. We state the two conditions separately. A fibration is \emph{non-isotrivial} if the isomorphism class of the smooth fibre varies with the base point. A surface is rational if it is birational to $\mathbb P^2$, and a smooth curve of genus at least two is hyperelliptic if it admits a degree-two morphism to $\Pone$.

\begin{theorem}\label{thm:tan}
Let $f\colon X\to\Pone$ be a non-isotrivial relatively minimal semistable fibration of genus $g\ge2$. If $s=5$, then $X$ is rational, $g\le9$, and the general fibre is nonhyperelliptic whenever $g\ge4$. In particular, every such fibration of genus $g\ge10$ has at least six singular fibres.
\end{theorem}

We prove Theorem~\ref{thm:tan} in Sections~\ref{sec:proof} and~\ref{sec:pencils}. We call such a fibration \emph{stable} if it has no vertical $(-2)$-curves, that is, smooth rational curves of square $-2$ in fibres. We identify fibrations $f_i\colon X_i\to\Pone$ if $f_2\circ\psi=\rho\circ f_1$ for an isomorphism $\psi\colon X_1\to X_2$ and an automorphism $\rho$ of $\Pone$.

\begin{theorem}\label{thm:stable}
Up to isomorphism and a change of base coordinate, there is exactly one non-isotrivial relatively minimal semistable fibration of genus nine over $\Pone$ with five singular fibres. This fibration is stable.
\end{theorem}

\newpage
For each $g\ge2$, let $s_{\min}(g)=\min_f |S_f|$, where $f$ ranges over the fibrations of genus $g$ in Theorem~\ref{thm:tan}. In 1981 Beauville constructed such a fibration with exactly six singular fibres in every genus $g\ge2$~\cite[Section~5, Exemple~2, pp.~106--107]{Beau}. His stable family has singular fibres, so it is non-isotrivial by separatedness as in the proof of Proposition~\ref{prop:example}. Resolving the ordinary double points of its total space inserts only vertical $(-2)$-curves. Together with Tan's lower bound and Theorems~\ref{thm:tan} and~\ref{thm:stable}, this gives
\[
 s_{\min}(9)=5,\qquad \boxed{s_{\min}(g)=6\quad(g\ge10)}.
\]

Theorem~\ref{thm:stable} is proved in Section~\ref{sec:nine}. Its example is a pencil of bidegree $(4,4)$ on $\Pone\times\Pone$. Two singular members are unions of lines in both rulings. The other three are unions of graphs of projectivities. The five fibres have $16,16,12,12,12$ nodes, respectively.

Write $q(X)=\dim H^1(X,\OO_X)$ for the irregularity, and call $X$ irregular if $q(X)>0$. Li, Xu and Zhang~\cite[abstract]{LXZ} obtained the six-fibre bound for $g\ge18$ in the presence of a separating node, one at which partial normalization disconnects the fibre. For their restrictions on $q(X)$ when $s=5$, see also~\cite[p.~2]{CMZ}. L\"u and Sun~\cite[Theorem~1.2]{LS} exclude $s=5$ for $q(X)\ge2$. A common argument handles the case $q(X)=1$ and the hyperelliptic case on rational surfaces.

\paragraph{Rational surfaces.}
The Wiman--Edge pencil gives a stable example in genus six~\cite[Remark~1.5]{CMZ}, \cite[Lemma~3.1, Theorem~3.4 and Corollary~3.11]{DFL}. For rational $X$ and nonhyperelliptic general fibre of genus $g\ge4$, Casta\~neda-Salazar, Mendes Lopes and Zamora~\cite[Theorem~1.1]{CMZ} prove that $s=5$ implies $g\le11$. Their description leaves two types of pencils for $g\ge9$. For the trigonal pencils we apply Langer's inequality~\cite[Theorem~0.1]{Langer} with a boundary supported on fibres and sections. Giving a larger coefficient to the transforms of certain ruling fibres excludes this case even in genus nine. In the other case, genus ten would yield five sets of lines forming a $5$-net, excluded by~\cite[Theorem~5.2]{KNP}. In genus nine the same component count determines the configuration of base points.

\paragraph{The branch divisor.}
For $s=5$, the irregular case and the rational hyperelliptic case with $g\ge4$ both lead to equality in the relative canonical divisor bound of Tan, Tu and Zamora~\cite[Theorem~2.1(1)]{TTZ}. In this case $X$ maps with degree two to $\Pone\times C$ for a fixed curve $C$. The branch points move on $C$. To bound the genus of $C$ and the number of these points simultaneously, we estimate the degree of each component of the branch divisor.

Let $C$ be a smooth connected projective curve of genus $h$. On $\Pone\times C$ write $V=[\{t\}\times C]$ and $H=[\Pone\times\{x\}]$ for the numerical classes of the fibres of the first and second projections, respectively. We write $D_1\sim D_2$ for linear equivalence and $D_1\equiv D_2$ if $D_1\cdot E=D_2\cdot E$ for every irreducible curve $E$, and $D^2=D\cdot D$. By the projective bundle formula the numerical divisor classes are generated by $V,H$, with $V^2=H^2=0$ and $V\cdot H=1$.

Let $R$ be a reduced effective divisor on this product containing no fibre of the first projection. Put
\[
 R_t=R|_{\{t\}\times C},\qquad
 r=R\cdot H,\qquad N=R\cdot V,\qquad R\equiv rV+NH .
\]
We view $R_t$ as a divisor of degree $N$ on $C$. For each irreducible component $Q$ of $R$ let $\widetilde Q$ be its normalization and put
\[
 n_Q=\deg(\widetilde Q\to\Pone),\qquad d_Q=\deg(\widetilde Q\to C)
\]
for the degrees of the induced projections. A constant map has degree zero. Thus $n_Q=Q\cdot V>0$, $d_Q=Q\cdot H\ge0$ and, summing over all components,
\[
 \sum_Q n_Q=N,\qquad \sum_Q d_Q=r.
\]

\newpage
\begin{theorem}\label{thm:branch}
Let $R\subset\Pone\times C$ be a reduced effective divisor containing no fibre of the first projection, with $r\ge1$, $N\ge2$ and $N\ge4$ if $h=0$. Let $S\subset\Pone$ be any set of $s\ge3$ points. Suppose that every point of $R_t$ has multiplicity at most two for all $t\in\Pone$, and that $R_t$ is reduced for $t\notin S$. Then
\begin{align}
 (N+4h-4)d_Q &\le (s-2-r)n_Q \qquad\text{for every }Q, \label{eq:component}\\
 2r(N+2h-2)&\le (s-2)N. \label{eq:total}
\end{align}
\end{theorem}

The set $S$ may include values with reduced $R_t$. In the application we take $S=S_f$. Section~\ref{sec:model} shows that after contracting the appropriate curves the resulting double cover has nodal fibres. This rules out triple collisions. Riemann--Hurwitz on the two general fibres gives $r=2$ and $N=2g+2-4h$. For $s=5$ the two bounds become
\begin{equation*}
 (2g-2)d_Q\le n_Q,\qquad N\le8(1-h).
\end{equation*}
The second forces $h=0$ and $g\le3$, since $N>0$. When $g=3$, equality in the sum forces $n_Q=4d_Q$ on every component. Example~\ref{ex:sharp} exhibits this ratio on both components of Beauville's divisor.

\paragraph{Contact orders.}
Section~\ref{sec:degrees} proves Theorem~\ref{thm:branch} by ordering the points on a finite cover of the base. The braid argument for marked rational curves in~\cite[Section~2]{Xing} motivates our use of boundary twisting. We give the full argument needed here without invoking any result of that preprint. On a fixed curve of arbitrary genus, Proposition~\ref{prop:contact} bounds the total contact of each moving point with the others, corrected by the self-intersection of its graph. The correction records the winding of a tangent frame. Corollary~\ref{cor:mark} interprets the difference as a cotangent degree. Summing these degrees in the rational case gives the genus bound of Corollary~\ref{cor:quotient}.

Throughout, page and theorem numbers refer to the linked preprint versions where available.

\section{Contact orders and boundary twists}\label{sec:contact}

Let $B$ and $C$ be smooth connected projective curves of genera $b$ and $h$, respectively. Fix a finite set $D\subset B$ with $m=|D|\ge1$ and $2b-2+m>0$. For an integer $N\ge2$ consider morphisms
\[
 u_i\colon B\longrightarrow C,\qquad
 \Gamma_i=\{(p,u_i(p))\mid p\in B\}\subset B\times C
 \qquad (1\le i\le N).
\]
Assume that $u_1(p),\ldots,u_N(p)$ are distinct for $p\notin D$ and that at most two labels take any given value at any $p\in B$. We call an equality $u_i(p)=u_j(p)$ with $i\ne j$ a collision. Several disjoint pairs may collide over the same point of $D$.

For $1\le i\le N$ and $p\in D$ set $k_{ip}=0$ if label $i$ has no partner at $p$. Otherwise let $j$ be its unique partner and choose a local coordinate $x$ at their common value. Put
\begin{equation*}
 k_{ip}=\operatorname{ord}_p(x\circ u_i-x\circ u_j).
\end{equation*}
Here $\operatorname{ord}_p$ denotes the order of vanishing in a local parameter at $p$. A change of $x$ multiplies the difference by a unit. Thus $k_{ip}$ is the local intersection number of the two graphs, which may be arbitrarily large.

\begin{proposition}\label{prop:contact}
Under these assumptions, suppose also that $N\ge4$ if $h=0$. Then for every $1\le i\le N$,
\begin{equation}\label{eq:contact}
 \left|\sum_{p\in D} k_{ip}-\Gamma_i^2\right|\le 2b-2+m.
\end{equation}
\end{proposition}

For a Lefschetz fibration of fibre genus at least two, the lifted monodromy relation in the mapping class group of a surface with boundary records the self-intersection of a section. See Smith~\cite[Lemma~2.3]{Smith} and Baykur, Korkmaz and Monden~\cite[Section~2.1]{BKM}. Here a disk enclosing a colliding pair turns once per unit of contact. Replacing just the $i$th point by a boundary circle lets us compare this rotation with the winding of a tangent vector along its graph.

\subsection{A coefficient for the boundary twist}\label{sec:twist}
Let $\Sigma$ be an oriented surface of genus $h$ with one boundary circle and $N-1$ punctures, with $h,N$ as in Proposition~\ref{prop:contact}. Write $G=\MC(\Sigma,\partial\Sigma)$ for the group of isotopy classes of orientation-preserving diffeomorphisms fixing the boundary pointwise throughout the isotopy. Punctures may be permuted. Products act from right to left. The positive Dehn twist $T$ parallel to the boundary makes one full turn across a collar and fixes both edges. We take the sign convention of~\cite[Section~3]{FHT}. The class $T$ is central, since conjugation takes a twist to the twist about the image curve.

Fix $x_0\in\partial\Sigma$. An arc is a path $\gamma\colon[0,1]\to\Sigma$ from $x_0$ to a point of $\partial\Sigma$. We take homotopies relative to both endpoints. An arc is essential if its class has no representative in $\partial\Sigma$. Such arcs exist, for example by crossing a handle or, on a punctured disk, by cutting off one puncture from the others.

\begin{lemma}\label{lem:twist}
There is a function $c\colon G\to\mathbb R$ such that for all $x,y\in G$ and $n\in\mathbb Z$,
\begin{equation}\label{eq:defect}
 c(T)=1,\qquad c(x^n)=n c(x),\qquad |c(xy)-c(x)-c(y)|\le1.
\end{equation}
It is invariant under conjugation and additive on commuting elements. If $x$ fixes the class of an essential arc, then $c(x)=0$.
\end{lemma}

\begin{proof}
These are properties of the Dehn twist coefficient of Feller, Hubbard and Turner~\cite[Proposition~12 and Corollary~14]{FHT}. We derive them here from their order on arcs. First, $T$ is nontrivial, as required there. Following a based loop across the collar shows that $T$ acts on $\pi_1(\Sigma,x_0)$ by conjugation by the boundary loop or its inverse. This group is free of rank $2h+N-1\ge3$. The image of the boundary loop in the abelianization is, up to sign, the nonzero sum of the independent puncture classes. Thus the boundary loop is nontrivial in the free group, whose centre is trivial.

For essential arc classes $I,J$, lift both arcs from the same lift of $x_0$ to the universal cover. For distinct classes choose representatives of the lifted classes disjoint except at their common initial point, and write $I<J$ if the lift of $J$ lies to the right of the lift of $I$. This gives a $G$-invariant total order. We use two properties of this order from~\cite[Definition~10 and Lemmas~11 and~18(iii),(iv)]{FHT}. For $x\in G$,
\begin{itemize}
\setlength{\itemsep}{0pt}
\item the integers~$k$ such that~$I\le T^kxI$ form a ray~$\{k\in\mathbb Z\mid k\ge k_0\}$ for some~$k_0$,
\item if~$J\le xJ$, then~$I\le TxI$.
\end{itemize}
Fix $I$. The first property with $x=1$ implies $TI>I$, since otherwise $T^{-j}I\ge I$ for all $j\ge0$. Applying the same property to $x$ and reversing the sign of the exponent gives a well-defined integer
\[
 P(x)=\max\{k\in\mathbb Z\mid T^k I\le xI\},\qquad
 T^{P(x)}I\le xI<T^{P(x)+1}I .
\]
In particular $P(T^n)=n$. Apply $x$ to the bounds for $yI$, commute $x$ past the powers of $T$, and insert the bounds for $xI$. This gives
\begin{equation}\label{eq:floor}
 P(x)+P(y)\le P(xy)\le P(x)+P(y)+1.
\end{equation}

For integers $n\ge1$ put $a_n=P(x^n)$. Iteration gives $j a_n\le a_{jn}\le j a_n+j-1$ for every $j\ge1$. Thus the intervals $[a_n/n,(a_n+1)/n]$ and $[a_j/j,(a_j+1)/j]$ both contain $a_{jn}/(jn)$. Their lengths tend to zero, so the left endpoints are Cauchy and their limit lies in every interval. Set
\begin{equation*}
 c(x)=\lim_{n\to\infty}\frac{P(x^n)}{n},\qquad P(x)\le c(x)\le P(x)+1.
\end{equation*}
Positive homogeneity follows by taking subsequences. Applying~\eqref{eq:floor} to~$x^n x^{-n}$ gives~$c(x^{-1})=-c(x)$, and~$c(T)=1$. If~$x$ fixes~$J$, the second geometric fact gives~$P(x^n)\ge-1$ for all integers~$n$. Applying the limit to both~$x$ and~$x^{-1}$ gives~$c(x)=0$.

The difference~$P(yx^ny^{-1})-P(x^n)$ is bounded independently of~$n$ by~\eqref{eq:floor}, proving conjugacy invariance. For commuting elements apply~\eqref{eq:floor} to~$x^ny^n$ and divide by~$n$. For arbitrary elements use the identity
\begin{equation*}
 (xy)^n=\left(\prod_{j=0}^{n-1}y^jxy^{-j}\right)y^n
\end{equation*}
with increasing indices from left to right. Each conjugate has~$P$-value between~$c(x)-1$ and~$c(x)$. The~$n$ multiplications in~\eqref{eq:floor} therefore give
\begin{equation*}
 n(c(x)-1)+P(y^n)\le P((xy)^n)\le n(c(x)+1)+P(y^n).
\end{equation*}
Division by~$n$ and passage to the limit prove the last inequality in~\eqref{eq:defect}.
\end{proof}

\subsection{The rotation at a collision}\label{sec:rotation}
\begin{proof}[Proof of Proposition~\ref{prop:contact}]
Fix a label $i$. Remove the interiors of sufficiently small disjoint closed disks $\Delta_p$ about $p\in D$ from $B$, and denote the remaining surface by $U$. A positive peripheral loop traverses $\partial\Delta_p$ counterclockwise in a complex coordinate on $\Delta_p$, the opposite of the orientation induced by $U$.

\emph{The tangent frame.}
The normal bundle of $\Gamma_i$ identifies with $u_i^*TC$, where $TC$ is the complex tangent line of $C$. Indeed, the map $(v,w)\mapsto w-du_i(v)$ on tangent spaces has kernel the tangent space of the graph. Since $U$ retracts to a graph, the complex line bundle $u_i^*TC$ on $U$ is trivial. Choose a smooth nowhere-zero section $\xi$. In a coordinate frame over $\Delta_p$, write $\xi$ along the positive peripheral loop as a map to $\mathbb C^*$. Denote its winding number by $w_p$, with one counterclockwise turn counted as $+1$. Then
\begin{equation}\label{eq:winding}
 \sum_{p\in D} w_p=\deg(u_i^*TC)=\Gamma_i^2.
\end{equation}
Indeed, extend the section smoothly across the disks with isolated zeros. Their indices inside each disk sum to its boundary winding, and the total index is the first Chern number of the line bundle.
In particular $\Gamma_i^2=(2-2h)\deg u_i$, since $\deg TC=2-2h$. We use degree zero for constant maps.

\emph{Framed monodromy.}
Let $j,k$ range from $1$ to $N$. Consider the configuration space
\[
 \mathcal F_i=\{(x_1,\ldots,x_N,\eta)\mid x_j\in C,\ x_j\ne x_k\ (j\ne k),\
                      0\ne\eta\in T_{x_i}C\}.
\]
Over such a configuration take the surface~$\Sigma$ obtained by puncturing~$C$ at the points $x_j$ for $j\ne i$ and replacing $x_i$ by its circle of oriented tangent rays. With~$\mathrm i=\sqrt{-1}$, a vector~$\eta$ parametrizes that boundary by sending~$\theta\in\mathbb R/2\pi\mathbb Z$ to the ray of~$e^{\mathrm i\theta}\eta$. These surfaces form a bundle with parametrized boundary. For nearby configurations, use translations in disjoint coordinate disks and a rotation matching the distinguished ray. Cutting off the small displacements in outer collars gives diffeomorphisms close to the identity and local trivializations.

The map $p\mapsto(u_1(p),\ldots,u_N(p),\xi(p))$ pulls this bundle back to $U$. Choose a basepoint $o\in U$ and identify the fibre there with $\Sigma$ respecting the boundary parametrization. Parallel transport up to isotopy defines a homomorphism
\[
 \mu\colon\pi_1(U,o)\longrightarrow G,
\]
where $\alpha\beta$ traverses $\beta$ first. A path from $o$ to a peripheral circle turns its positive loop into a based loop $\ell_p$. A change of path conjugates its image.

\emph{The peripheral calculation.}
The disks $\Delta_p$ were chosen small enough that the points remain in disjoint round coordinate disks about their distinct limiting values at $p$. First forget the tangent vector. The motion of a singleton contracts inside its disk. For a pair, write its two coordinates as $z_0\pm v/2$ with $v\ne0$. Move $z_0$ linearly to the disk centre while keeping $v$ fixed. This stays in the disk by convexity, since $|v|$ is less than its diameter. Now rescale $v$ to small constant length. Its winding number is the contact order by the argument principle. The motion is therefore freely homotopic to a rigid rotation through that many turns.

Realize each rotation by an isotopy tapered to the identity in an outer annulus. The time-one maps are powers of twists about curves enclosing the respective pairs. Their supports are disjoint. Transport their product to the reference surface along the chosen path, incorporating the free homotopy in the transport, and call the result $M_p$. The differential of this motion turns the frame at the $i$th point through $k_{ip}$ full turns, with zero turns for a singleton.

The coordinate frame trivializes the extra vector coordinate as a factor $\mathbb C^*$. The prescribed loop thus requires a further $w_p-k_{ip}$ turns of this vector alone. A single positive turn, tapered to zero in a disk containing only the distinguished point, produces a boundary twist $T^\varepsilon$. The sign $\varepsilon\in\{1,-1\}$ is independent of $p$ since all coordinate changes preserve orientation. Centrality of $T$ now gives
\begin{equation}\label{eq:peripheral}
 \mu(\ell_p)=M_p\,T^{\varepsilon(w_p-k_{ip})}.
\end{equation}
For example, the pair $x=0$, $x=z^k$ in a base parameter $z$ turns $k$ times. To keep a constant coordinate frame one must undo all $k$ turns at the distinguished point.

\emph{Measuring the boundary twist.}
Use the coefficient~$c$ of Lemma~\ref{lem:twist}. Each pair twist fixes the class of an essential arc. If the pair contains the distinguished point, take an arc inside the pair disk cutting off its partner. On the other side there is a handle or at least one other puncture, so neither side is an unpunctured disk. If the pair omits the distinguished point, take an arc through a handle outside the disk when~$h>0$. On a sphere use an arc cutting off a puncture outside the pair, available since~$N\ge4$. In each case the arc can start at the prescribed boundary basepoint.

Each of these twists therefore has coefficient zero. Since the twists over a given~$p$ commute, additivity and conjugacy invariance give~$c(M_p)=0$.

The last two properties in~\eqref{eq:defect} make $c$ a homogeneous quasimorphism of defect at most one. We give a direct proof of the corresponding surface bound (compare~\cite[Proposition~2.74 and Theorem~2.79]{Cal}).

Choose generators $\alpha_j,\beta_j$ for the $b$ handles and paths to the boundary circles so that, for some ordering $p_1,\ldots,p_m$ of $D$, the surface relation reads
\[
 \prod_{j=1}^b [\alpha_j,\beta_j]\ \prod_{k=1}^m\ell_{p_k}=1,
 \qquad [x,y]=xyx^{-1}y^{-1}.
\]
Products are written in increasing index order from left to right, with empty product $1$. This is the relation from cutting the surface to a polygon. Reversing its orientation if necessary makes all peripheral loops positive, since $[x,y]^{-1}=[y,x]$. Applying $\mu$ and using~\eqref{eq:winding} and~\eqref{eq:peripheral} gives
\[
 \prod_{j=1}^b [\mu(\alpha_j),\mu(\beta_j)]\ \prod_{k=1}^m M_{p_k}
  = T^{\varepsilon(\sum_{p\in D} k_{ip}-\Gamma_i^2)}.
\]
By conjugacy invariance $c(xyx^{-1})=c(y)=-c(y^{-1})$, so $|c([x,y])|\le1$ by~\eqref{eq:defect}. The left side has $b+m\ge2$ factors because $m\ge1$ and $2b-2+m>0$. The product of all but the last commutes with the last, since their product is central. We therefore use the defect bound only $b+m-2$ times and add exactly at the final multiplication. As $c(T)=1$, the absolute value of the exponent is at most $b+(b+m-2)$. This proves~\eqref{eq:contact}.
\end{proof}

\begin{corollary}[Cotangent degree at a separated mark]\label{cor:mark}
In the setting of Proposition~\ref{prop:contact}, blow up successively the reduced points where two current sections meet, taking strict transforms until the sections are disjoint. Let $\widehat Y\to B$ be the resulting projection, $s_i\colon B\to\widehat Y$ the separated sections and $L_i=s_i^*\Omega^1_{\widehat Y/B}$ their cotangent lines. For $\psi_i=c_1(L_i)\in H^2(B,\mathbb Z)$ one has
\begin{equation}\label{eq:mark}
 \langle\psi_i,[B]\rangle=\deg L_i
 =\sum_{p\in D} k_{ip}-\Gamma_i^2\le2b-2+m
 \qquad (1\le i\le N),
\end{equation}
where $[B]$ is the fundamental class with its complex orientation.
\end{corollary}

\begin{proof}
Near a contact of order~$k$, translate the first graph to~$x=0$ and write the other as~$x=t^ku(t)$, with~$t$ a local base coordinate and~$u(0)\ne0$. In the chart~$x=tx_1$ the new graphs are~$x_1=0$ and~$x_1=t^{k-1}u(t)$. Their points over~$t=0$ lie in the smooth locus of the projection. Repeating this process separates the two graphs in exactly~$k$ blowups. No third graph passes through the centre, and simultaneous pairs use disjoint neighbourhoods.

Each blowup lowers the self-intersection of each graph through its centre by one, since its strict transform is its pullback minus the exceptional curve of square~$-1$. Along a separated section, the vertical tangent line is its normal line, as the differential of the section splits the tangent sequence. Dualizing gives~$\deg L_i=-s_i(B)^2$. Summing the changes and applying Proposition~\ref{prop:contact} proves~\eqref{eq:mark}.
\end{proof}

\section{Degrees of the branch components}\label{sec:degrees}

We now apply the contact estimate to a divisor $R$ as in Theorem~\ref{thm:branch}. The key is to keep track of the component on which each labelled point moves.

\begin{proof}[Proof of Theorem~\ref{thm:branch}]
\emph{Ordering the points.}
Put $U_0=\Pone\setminus S$ and let $\widetilde R$ be the disjoint union of the normalizations $\widetilde Q$ of the components $Q$ of $R$. The projection $R\to\Pone$ is finite, being proper with finite fibres~\cite[Tag 02LS]{Stacks}. A simple zero on a fibre gives a local graph by the implicit function theorem. Thus over $U_0$ the curves $\widetilde R$ and $R$ agree and form a finite \'etale cover of degree $N$.

In the $N$-fold fibre product of $\widetilde R$ over $\Pone$, consider over $U_0$ the tuples with pairwise distinct entries. These tuples form a nonempty finite \'etale cover of $U_0$. Indeed, over $U_0$ the product is finite \'etale, and the diagonals are open and closed because the diagonal of a separated \'etale map is both a section of an \'etale projection and a closed immersion~\cite[Tags 0BL6 and 024T]{Stacks}. Take one connected component. Its image is open and closed in $U_0$, so it covers $U_0$.

The chosen component is smooth and connected, hence irreducible. Normalize its reduced closure in the full fibre product. The result is a smooth connected projective curve $B$ with a finite map $\rho\colon B\to\Pone$, since the product is finite over $\Pone$ and normalization is finite~\cite[Tag 0BXR]{Stacks}. The construction leaves the chosen component unchanged over $U_0$. Let $a=\deg\rho$, $D=\rho^{-1}(S)$ as a set, $m=|D|$ and $b=g(B)$. If $e_p(\rho)$ is the ramification index at $p$, then $\sum_{p\in D}(e_p(\rho)-1)=as-m$. There is no other ramification, so Riemann--Hurwitz gives
\begin{equation}\label{eq:log}
 2b-2+m=a(s-2)>0.
\end{equation}

\emph{Restriction to a fibre.}
Each coordinate of the product defines a morphism $B\to\widetilde R$, including at the points of $D$. Composing with $\widetilde R\to C$ gives $u_i\colon B\to C$ for $1\le i\le N$. Let $\Gamma_i$ be its graph and put $\pi_B=\rho\times\mathrm{id}_C$. Then
\[
 R'=\pi_B^*R=\sum_{i=1}^N\Gamma_i,\qquad
 R_{\rho(p)}=\sum_{i=1}^N [u_i(p)]\quad\text{on }C\quad(p\in B).
\]
The decomposition into graphs holds over $B\setminus D$, and neither side contains a fibre over $D$. For the second, restrict to $\{p\}\times C$. Each graph cuts this fibre once and $\pi_B$ is the identity on its $C$-coordinate. Thus the ramification index of $\rho$ does not enter the second equality. In particular, no three labels coincide, even over $D$.

\emph{One component at a time.}
Since $B$ is connected, each coordinate maps to a single $\widetilde Q$. Exactly $n_Q$ labels map to it, as one sees over $U_0$. For such a label $i$ the map $B\to\widetilde Q$ has degree $a/n_Q$, since its composite with $\widetilde Q\to\Pone$ is $\rho$. Consequently
\[
 e_i:=\deg u_i=\frac{a d_Q}{n_Q},
 \qquad \Gamma_i^2=(2-2h)e_i
\]
by~\eqref{eq:winding}. On the graph $\Gamma_i\simeq B$ the classes $\pi_B^*V$ and $\pi_B^*H$ have degrees $a$ and $e_i$ respectively, by pullback along $\rho$ and $u_i$. This also holds for a constant $u_i$, when $e_i=0$. Thus $R'\cdot\Gamma_i=ar+Ne_i$. Each intersection of $\Gamma_i$ with the other graphs contributes its full contact order, and hence
\begin{align}
 \sum_{p\in D} k_{ip}-\Gamma_i^2
  &= (R'-\Gamma_i)\cdot\Gamma_i-\Gamma_i^2 \notag\\
  &= ar+(N+4h-4)e_i. \label{eq:individual}
\end{align}
By Proposition~\ref{prop:contact} and~\eqref{eq:log}, this is at most $a(s-2)$. Multiplication by $n_Q/a$ gives~\eqref{eq:component}. The two degree sums in Section~\ref{sec:intro} now give
\[
 (N+4h-4)r\le (s-2-r)N,
\]
which is~\eqref{eq:total}.
\end{proof}

\begin{example}[Equality with higher contact]\label{ex:sharp}
We use Beauville's genus-three construction~\cite[Section~5, Exemple~2 and Remarques~1, pp.~106--107]{Beau}, also discussed in~\cite[Example~5.12]{Bieri}. We normalize the three critical values to $0,1,\infty$. On~$\Pone_t\times\Pone_x$ take the sum of the graphs~$t=v(x)$ and~$t=\alpha(v(x))$, where
\begin{equation*}
 v(x)=\frac{(x^2+1)^2}{4x^2},\qquad \alpha(t)=\frac{1}{1-t}.
\end{equation*}
Each graph has $(n_Q,d_Q)=(4,1)$, so $(r,N)=(2,8)$. The zeros and poles of $v$ and the identity $v(x)-1=(x^2-1)^2/(4x^2)$ give two points of index two over each of $0,1,\infty$. They account for the full ramification degree $2\cdot4-2=6$. Since $\alpha$ cycles these values, the two graphs contribute disjoint pairs of double points on each of the three fibres. The graphs meet precisely over the fixed points of $\alpha$, the two roots of $t^2-t+1=0$. At each root there are four transverse intersections, since $v$ is unramified there and $\alpha'(t)=t^2\ne1$. Thus $s=5$, and both sides of~\eqref{eq:component} equal four on each component.

One can also see equality before summation. Order the points by~$t=v(y)$ on~$\Pone_y$. Put~$L(y)=(y+\mathrm i)/(y-\mathrm i)$. Direct substitution gives~$v(L(y))=(y^2-1)^2/(y^2+1)^2=\alpha^{-1}(v(y))$. The eight maps are therefore
\begin{equation*}
 x=\gamma(y)\quad\text{and}\quad x=\gamma(L(y)),\qquad
 \gamma\in\{z\mapsto z,\ z\mapsto -z,\ z\mapsto 1/z,\ z\mapsto -1/z\}.
\end{equation*}
Indeed the four transformations $\gamma$ preserve $v$ and exhaust a general fibre. Each of the eight maps has degree one, so its graph has square two. There are $3\cdot2+2\cdot4=14$ points on $\Pone_y$ above the five exceptional values. At each of the first six points a ramified branch has local equation $u^2=z^2$ after base change, in suitable target and base coordinates $u,z$. At each of the other eight, transversality is preserved by the unramified base change. Thus at every one of the fourteen points each label meets exactly one other label with order one. In~\eqref{eq:contact} we obtain $14-2=12$ on both sides.

For an integer $\ell\ge1$, choose a coordinate sending the two fixed values of $\alpha$ to $0$ and $\infty$. Pull the original divisor back by the power map $z\mapsto z^\ell$ in this coordinate. A general fibre still consists of eight distinct points. Since no component is vertical, the pullback is generically reduced. It is reduced everywhere, since a Cartier divisor on a smooth surface has no embedded points. Over the fixed values a transverse difference of sheets acquires order $\ell$, while the fibre multiplicities remain two. Each of the other three exceptional values has $\ell$ distinct preimages. Thus $s=3\ell+2$ and $(r,N)=(2\ell,8)$. Both sides of~\eqref{eq:total} equal $24\ell$. Counting contacts without their orders would miss this equality for $\ell>1$.
\end{example}

\begin{example}[Three points on a sphere]\label{ex:three}
The restriction~$N\ge4$ for~$h=0$ matters. On~$\Pone_t\times\Pone_x$ take the graphs
\begin{equation*}
 x=t,\qquad x=t+4,\qquad x=2-1/t.
\end{equation*}
The first two meet only at infinity, with contact two since $1/t-1/(t+4)=4/(t(t+4))$. Their differences from the third map are $(t-1)^2/t$ and $(t+1)^2/t$. At zero only the third map has a pole, and at infinity it is finite. The exceptional set is therefore $\{-1,1,\infty\}$, with no triple collision. Here $r=N=s=3$ and every component has both degrees one. Formula~\eqref{eq:component} would require $-1\le-2$. The failure is also visible in the proof of Proposition~\ref{prop:contact}. On a three-pointed sphere the twist enclosing the two points other than the distinguished one is itself a boundary twist.
\end{example}

\section{The double cover and its special fibres}\label{sec:model}

From here on $f\colon X\to\Pone$ satisfies the hypotheses of Theorem~\ref{thm:tan}, and $s=|S_f|$. Fix a general fibre $F=X_{t_0}$. Choose a canonical divisor $K_X$ and take $K_{\Pone}=-2[t_0]$. Put
\[
 A=K_X+F,\qquad K_f=K_X-f^*K_{\Pone}=K_X+2F,\qquad \delta=A^2 .
\]
Since $F^2=0$ and $K_X\cdot F=2g-2$ by adjunction,
\begin{equation}\label{eq:adjoint}
 A^2=K_X^2+4(g-1)=K_f^2-4(g-1).
\end{equation}
The proof of~\cite[Theorem~2.1(1), pp.~5--6]{TTZ} gives base-point-freeness of $|2A|$ for $g\ge3$ and of $|3A|$ for $g=2$. The hypotheses hold because $f$ is relatively minimal and variation of the smooth fibres excludes local triviality. Thus $|6A|$ is free in both cases. In particular $A$ is nef, meaning $A\cdot E\ge0$ for every irreducible curve $E$, and $\delta\ge0$.

Tan, Tu and Zamora identify $\delta=0$ with a double cover construction. Applying Theorem~\ref{thm:branch} requires a bound on the multiplicities of the branch points on \emph{every} fibre. We give the construction and prove the bound by comparing the contracted fibre with a nodal curve of the same arithmetic genus.

\begin{lemma}\label{lem:model}
Suppose $\delta=0$. There is a surjective morphism $\varphi\colon X\to C$ with connected fibres to a smooth connected projective curve $C$ of genus $h$, with general fibre isomorphic to $\Pone$. The map $(f,\varphi)$ factors as a birational morphism to a normal surface $Z$ followed by a finite flat double cover $\pi\colon Z\to\Pone\times C$. Its branch divisor $R$ is reduced and satisfies
\begin{equation}\label{eq:type}
 R\equiv 2V+NH,\qquad N=2g+2-4h>0.
\end{equation}
It contains no fibre of the first projection. For all $t\in\Pone$ the point multiplicities of $R_t$ are at most two, and $R_t$ is reduced if $t\notin S_f$.
\end{lemma}

\begin{proof}
\emph{The two morphisms.}
The image of the morphism defined by $|6A|$ is a curve. Indeed, $A\cdot F=2g-2>0$ excludes a point, and a surface image would give $(6A)^2>0$ by intersecting with two general hyperplanes. Stein factorization gives $\varphi\colon X\to C$ with connected fibres and $6A\sim\varphi^*L$, where $\sim$ denotes linear equivalence and $L$ is a divisor of positive degree on $C$. This curve is normal since $X$ is normal, hence smooth. As $A\cdot F>0$, the map $F\to C$ is nonconstant. A general fibre $G_\varphi$ of $\varphi$ is smooth by generic smoothness, and
\[
 G_\varphi^2=A\cdot G_\varphi=0,\qquad
 2g(G_\varphi)-2=K_X\cdot G_\varphi=-F\cdot G_\varphi<0.
\]
Thus $G_\varphi\simeq\Pone$ and $F\cdot G_\varphi=2$. Restriction to $G_\varphi$ shows that $(f,\varphi)$ is dominant of degree two. Take its Stein factorization~\cite[Tag 03H0]{Stacks}
\[
 X\xrightarrow{\ \sigma\ } Z\xrightarrow{\ \pi\ }Y=\Pone\times C .
\]
On the open set where the product map is finite, its Stein factorization has first map an isomorphism. Hence $\sigma$ is birational and $\pi$ is finite of degree two. We have $\sigma_*\OO_X=\OO_Z$, so $Z$ is normal, since the regular functions on each open subset are the regular functions on its inverse image in $X$. By Serre's depth condition a normal surface is Cohen--Macaulay. At closed points the local dimensions on $Z$ and the smooth surface $Y$ are both two, and the fibres are zero-dimensional. Miracle flatness~\cite[Tag 00R4]{Stacks} gives flatness there, hence everywhere.

\emph{The contracted curves.}
An irreducible curve $E$ is contracted by $\sigma$ precisely when both projections are constant on $E$, equivalently when $E\subset X_t$ for some $t$ and $A\cdot E=0$. Such an $E$ is a proper component since $A\cdot X_t>0$. From $E\cdot X_t=0$, reducedness and connectedness we obtain
\begin{equation*}
 E^2=-E\cdot(X_t-E)<0,\qquad K_X\cdot E=0.
\end{equation*}
Write $\chi(\mathcal E)=\sum_{j=0}^{\dim Y'}(-1)^j\dim H^j(Y',\mathcal E)$ for a coherent sheaf on a projective scheme $Y'$. The arithmetic genus of a projective curve $W$ is $p_a(W)=1-\chi(\OO_W)$. Adjunction gives $2p_a(E)-2=E^2<0$, so $p_a(E)=0$. Thus $E$ is a smooth rational curve of square $-2$. It meets the rest of the nodal fibre in exactly two distinct points. The contracted curves therefore form disjoint chains. A cycle would be an entire connected fibre on which $A$ had degree zero. Away from the finitely many images of the chains, $\sigma$ is proper with finite fibres, hence finite~\cite[Tag 02LS]{Stacks}. There it is an isomorphism because $\sigma_*\OO_X=\OO_Z$.

\emph{The scheme fibres.}
Write $Z_t$ for the scheme fibre over $t$ of the composite $Z\to Y\to\Pone$, and $\sigma_t\colon X_t\to Z_t$ for the induced map. First we show that $Z_t$ is reduced. Over a neighbourhood of $t$ with parameter $z$, push forward
\begin{equation*}
 0\longrightarrow\OO_X\xrightarrow{\ z\ }\OO_X\longrightarrow\OO_{X_t}\longrightarrow0
\end{equation*}
by $\sigma$. Left exactness and $\sigma_*\OO_X=\OO_Z$ give an injection on $Z_t$
\[
 \OO_{Z_t}=\OO_Z/z\OO_Z\ \hookrightarrow\ 
             (\sigma_t)_*\OO_{X_t}.
\]
The algebra on the right is reduced since $X_t$ is reduced. Moreover, on each of $X$ and $Z$ the fibres over $\Pone$ are linearly equivalent effective Cartier divisors. The divisor exact sequences show that the Euler characteristic of their structure sheaves is constant. Since $\sigma$ is an isomorphism on a general fibre,
\[
 \chi(\OO_{X_t})=\chi(\OO_{Z_t})=1-g \quad\text{for all }t.
\]

On the nodal curve $X_t$ remove each contracted rational component in turn and identify its two attaching points on the remaining curve. The points may lie on the same component. Gluing two distinct smooth points gives a node~\cite[Tag 0E3M]{Stacks}. The other members of a chain still have two attachments after each step. The Euler characteristic of the structure sheaf is unchanged, since the removed projective line contributed one and its attachments subtracted two, while the new node subtracts one.

Let $W$ be the resulting nodal curve. Since $\sigma_t$ is constant on each chain, the gluing property gives a surjective map $\nu\colon W\to Z_t$. It is proper and every component maps nonconstantly, so it is finite. It is an isomorphism away from the chain images. Surjectivity and reducedness of $Z_t$ give
\[
 0\longrightarrow\OO_{Z_t}\longrightarrow\nu_*\OO_W
 \longrightarrow\mathcal T\longrightarrow0
\]
with $\mathcal T$ of finite length. As $\nu$ is finite, this length equals $\chi(\OO_W)-\chi(\OO_{Z_t})=0$. Thus $\nu_*\OO_W=\OO_{Z_t}$ as algebras, and the finite map $\nu$ is an isomorphism. In particular $Z_t$ is nodal, and it is smooth if $X_t$ is smooth.

\emph{The branch divisor.}
The trace splits the locally free rank-two algebra $\pi_*\OO_Z$ into scalars and a trace-zero line. For a local generator $w$ of this line, Cayley--Hamilton gives $w^2=u$ for a regular function $u$ on $Y$. A change of generator multiplies $u$ by the square of a unit. Thus the equations $u=0$ define the branch divisor $R$. If $u$ had order at least two along a prime with uniformizer $v$, then $w/v$ would be integral over the local algebra but outside the free span of $1,w$. This contradicts normality of $Z$, so $R$ is reduced.

General fibres of both projections of $Y$ avoid the images of the contracted chains. The resulting double covers are $F\to C$ and $G_\varphi\to\Pone$. By Riemann--Hurwitz their branch degrees are
\[
 R\cdot V=2g+2-4h,\qquad R\cdot H=2.
\]
These determine the numerical class in~\eqref{eq:type}. A fibre $\{t\}\times C$ contained in $R$ would give $w^2=0$ on $Z_t$, contrary to reducedness. As $R\cdot H=2$, the divisor is nonempty, and all its components dominate $\Pone$. Hence $N=R\cdot V>0$.

At a zero of order~$j\ge1$ of~$u|_{\{t\}\times C}$, take a local coordinate $x$ on $C$ and write $u=x^j a(x)$ on the fibre with $a(0)\ne0$. Dividing $w$ by a local holomorphic square root of $a$ gives the analytic fibre equation $w^2=x^j$. This is smooth for~$j=1$ and nodal for~$j=2$. For~$j\ge3$ the tangent cone is a double line, impossible on~$Z_t$. This proves the assertion about~$R_t$.
\end{proof}

\begin{corollary}[Rational quotient]\label{cor:quotient}
In Lemma~\ref{lem:model}, suppose~$C\simeq\Pone$. Then
\begin{equation}\label{eq:genus}
 4g\le (g+1)(s-2).
\end{equation}
In particular, five singular fibres force~$g\le3$.
\end{corollary}

\begin{proof}
We derive~\eqref{eq:genus} directly from cotangent degrees. Use the notation of Section~\ref{sec:degrees} with $S=S_f$, $N=2g+2$ and $s\ge5$ by~\cite[Theorem~1]{Tan}. Write $V_B,H_B$ for the fibre classes of the first and second projections of $B\times\Pone$. Then
\begin{equation*}
 R'=\sum_{i=1}^N\Gamma_i\equiv2aV_B+NH_B,\qquad
 (R')^2=4aN,\qquad \sum_{i=1}^N\deg u_i=R'\cdot H_B=2a.
\end{equation*}
By~\eqref{eq:winding}, $\sum_{i=1}^N\Gamma_i^2=4a$. Each pairwise intersection contributes twice in Corollary~\ref{cor:mark}, once for each label. Hence
\[
 \sum_{i=1}^N\deg L_i
 =2\sum_{1\le i<j\le N}\Gamma_i\cdot\Gamma_j-\sum_{i=1}^N\Gamma_i^2
 =(R')^2-2\sum_{i=1}^N\Gamma_i^2=4a(N-2).
\]
By~\eqref{eq:mark} and~\eqref{eq:log} this sum is at most~$Na(s-2)$. Substituting~$N=2g+2$ and dividing by~$2a$ gives~\eqref{eq:genus}. When~$s=5$ it reads~$4g\le3(g+1)$.
\end{proof}

\section{Reduction to rational surfaces}\label{sec:proof}

Suppose $s=5$ and keep the notation $\delta=(K_X+F)^2$. For $\delta>0$ the numerical argument below appears in Lu's notes~\cite[p.~104, Lemma~5.5.3 and Corollary~5.5.4]{Lu}, where the conclusion for irregular surfaces is attributed to Yu~\cite{Yu}. See also Casta\~neda-Salazar and Zamora~\cite{CZ} and the account in~\cite[pp.~2,~5]{CMZ}.

\begin{lemma}\label{lem:reduction}
If $s=5$ and $\delta>0$, then $X$ is rational. If also $g\ge4$, the general fibre is nonhyperelliptic and $g\le11$.
\end{lemma}

\begin{proof}
By~\cite[Corollary~2.2]{TTZ}, $X$ is rational or birationally ruled. Suppose it is nonrational. Then $X$ is birational to $\Pone\times C_0$ for a smooth projective curve $C_0$ of positive genus. Birational invariance of the cohomology of the structure sheaf and the product formula give
\[
 q:=q(X)=g(C_0)\ge1,\qquad \chi(\OO_X)=1-q.
\]
For a lower bound on $\delta$, recall that $A$ is nef and $A^2>0$, so $A$ is big. Kawamata--Viehweg vanishing on the smooth projective surface $X$ gives $H^j(X,\OO_X(K_X+A))=0$ for $j>0$ by~\cite[Lemma~2.1 and Theorem~2.2 with zero boundary]{Laz}. As in~\cite[proof of Theorem~3.2]{CMZ}, Riemann--Roch and $K_X=A-F$ now yield
\begin{equation}\label{eq:rr}
 0\le\dim H^0(X,\OO_X(K_X+A))
 =1-q+\frac{(K_X+A)\cdot A}{2}=\delta-g+2-q.
\end{equation}

For the upper bound let $\eul(X)$ denote the topological Euler characteristic and put $\eul_f=\eul(X)+4(g-1)$. By semistability this is the total number of nodes in the fibres. In the relative canonical model let $\mathcal N$ consist of the images of the contracted chains and the fibre nodes in the smooth locus of the surface~\cite[Section~1, p.~3]{TTZ}. For $x\in\mathcal N$ let $\mu_x$ be the length of the chain of $(-2)$-curves contracted to $x$, with $\mu_x=0$ at a node off the chains. Each chain accounts for $\mu_x+1$ nodes on the original fibre. Hence the weighted count satisfies
\[
 r_f:=\sum_{x\in\mathcal N}\frac{1}{\mu_x+1}
 \ \le\ \sum_{x\in\mathcal N}(\mu_x+1)=\eul_f .
\]
Tan's refined canonical class inequality for a base of genus zero~\cite[p.~3, (1.1) and~(1.3)]{TTZ} gives, with $e=5$ as allowed in~\cite[proof of Lemma~3.1, (5)]{Tan},
\begin{equation*}
 e^2\bigl(K_X^2-(2g-2)(-6+s-s/e)\bigr)\le 3r_f\le3\eul_f.
\end{equation*}
With $e=s=5$, the expression in parentheses on the left is $K_X^2+4(g-1)=\delta$. Noether's formula $\eul(X)=12\chi(\OO_X)-K_X^2$ then gives
\begin{equation}\label{eq:tan}
 25\delta\le3\eul_f=3\bigl(12(1-q)+8(g-1)-\delta\bigr).
\end{equation}
Combining~\eqref{eq:rr} and~\eqref{eq:tan} gives
\begin{equation*}
 28(g+q-2)\le28\delta\le36(1-q)+24(g-1),\qquad g+16q\le17.
\end{equation*}
The last inequality contradicts $q\ge1$ and $g\ge2$.

We have proved that $X$ is rational. If $g\ge4$, the classification in~\cite[Theorem~3.2(i)]{CMZ} now applies. Indeed $f$ is relatively minimal, semistable and non-isotrivial with exactly five singular fibres. A hyperelliptic general fibre would force $\delta=0$. For a nonhyperelliptic general fibre, Theorem~1.1 of~\cite{CMZ} gives $g\le11$.
\end{proof}

\section{Pencils on rational surfaces}\label{sec:pencils}

In Sections~\ref{sub:weighted} and~\ref{sub:models} we assume that $X$ is rational, $s=5$, $g\ge9$ and the general fibre is nonhyperelliptic. We retain $\mathcal N,\mu_x,r_f$ from Section~\ref{sec:proof}. We first compute how the coefficients of sections enter the canonical class inequality.

\subsection{An inequality with sections}\label{sub:weighted}

Let $\sigma\colon X\to Z$ contract the vertical $(-2)$-curves, so $Z$ is the relative canonical model. Write $Z_t$ for its fibre over $t$, and set $B=\sum_{t\in S_f}Z_t$. For a boundary $D$ with rational coefficients such that $K_Z+D$ is $\mathbb Q$-Cartier, put
\[
 \Phi(D)=3\eul_{\rm orb}(Z,D)-(K_Z+D)^2 ,
\]
where $\eul_{\rm orb}$ is Langer's orbifold Euler number~\cite[p.~2]{Langer}.

\begin{proposition}\label{prop:weighted}
Let $E_1,\ldots,E_p$ be pairwise disjoint sections of square $-1$ on $X$ avoiding every vertical $(-2)$-curve. Set $E=\sum_{i=1}^p\sigma(E_i)$, allowing $p=0$. For $u,\beta\in\mathbb Q$ with $1/5\le u\le3/5$ and $0\le\beta\le1$ put $D=(1-u)B+\beta E$. Then
\begin{equation}\label{eq:phi}
 0\le\Phi(D)=3u^2r_f-K_X^2-(1+5u)(2g-2)
                 +\bigl(\beta^2-(5u-1)\beta\bigr)p .
\end{equation}
In particular, taking $\beta=(5u-1)/2$ gives
\begin{equation}\label{eq:weighted}
 3u^2r_f\ge K_X^2+(1+5u)(2g-2)+\frac{(5u-1)^2}{4}\,p .
\end{equation}
\end{proposition}

\begin{proof}
Put $\alpha=1-u$. Both coefficients belong to $[0,1]$. The surface $Z$ is normal and projective. At $x\in\mathcal N$ put $m=\mu_x+1$. The surface germ is smooth for $m=1$ and of type $A_{m-1}$ otherwise~\cite[Section~1, p.~3]{TTZ}. In particular $K_Z$ is Cartier and $\sigma^*K_Z=K_X$. Indeed the discrepancy divisor is exceptional and has intersection zero with each exceptional curve by adjunction, so vanishes by negative definiteness.

Since $\sigma$ is proper and birational and $Z$ is normal, $\sigma_*\OO_X=\OO_Z$. The argument for the scheme fibres in Lemma~\ref{lem:model} applies to this contraction of rational bridges and shows that each $Z_t$ is nodal. Each section avoids the exceptional locus and meets each fibre once transversely at a smooth point of the fibre. Thus $\sigma^*(K_Z+D)$ on $X$ is $K_X$ plus the reduced singular fibres with coefficient $\alpha$ and the sections with coefficient $\beta$. This boundary has normal crossings in local analytic coordinates, so the pair is log canonical. Moreover $K_X+F$ has a section since $H^0(X,\OO_X(K_X+F))$ surjects onto $H^0(F,\omega_F)$ by $H^1(X,\OO_X(K_X))=0$. As $5\alpha\ge1$, a positive multiple of $K_Z+D$ is linearly equivalent to an effective divisor, by pushing down from $X$.

We can therefore use Langer's orbifold Bogomolov--Miyaoka--Yau inequality~\cite[Theorem~0.1]{Langer},
\[
 (K_Z+D)^2\le 3\eul_{\rm orb}(Z,D).
\]
We recall the local contributions to this Euler number. In the stratification by the boundary, a smooth branch of coefficient $c$ has weight $1-c$, and at a transverse crossing the weights multiply~\cite[p.~2 and Theorem~8.3 with one zero coefficient]{Langer}. The open complement has weight one. Each stratum contributes its compactly supported Euler characteristic times its weight.

At a fibre node the analytic equation over a base coordinate $z$ can be written $xy=z^m$. To see this, embed the germ as a hypersurface in three variables. For a singular surface the parameter $z$ has nonzero linear part, since the fibre node has embedding dimension two. We may take $z$ as one of the variables. The equation at $z=0$ has nondegenerate quadratic part in the other two variables. Translate its critical point in these variables to the origin by the implicit function theorem. After subtracting the critical value the defining function has the form $(x,y)M(x,y,z)(x,y)^{\mathsf t}$ with $M$ analytic, symmetric and invertible at the origin. Analytic completion of squares reduces this expression to $xy$. Thus $xy=h(z)$, and the order of $h$ is $m$ since the Jacobian algebra has length $m-1$ for $A_{m-1}$. A unit can be absorbed into $x$. In the smooth case the node itself gives $z=xy$ in local coordinates.

The map $(v,w)\mapsto(v^m,w^m,vw)$ is a quotient of degree $m$, unramified away from the origin. It pulls back $z=0$ to the two coordinate axes. The local orbifold Euler number is therefore $u^2/m$ by~\cite[(0.2.2)]{Langer}. Put $a=2g-2$. Over the complement of the five values the Euler characteristic is $3a$ by multiplicativity for the smooth proper family. A nodal fibre with $k$ nodes has Euler characteristic $-a+k$, so deleting its nodes leaves $-a$. Before adding the sections this gives $3a-5ua+u^2r_f$. Each section has weighted Euler characteristic $2-5+5u$ before it is assigned a coefficient. Hence
\begin{align*}
 \eul_{\rm orb}(Z,D)&=(3-5u)a+u^2r_f+\beta(3-5u)p,\\
 (K_Z+D)^2&=K_X^2+10(1-u)a+
 \bigl(2\beta(4-5u)-\beta^2\bigr)p.
\end{align*}
The second line uses $K_X\cdot E_i=-1$ and $F\cdot E_i=1$. Subtraction gives~\eqref{eq:phi}, and the minimum of the quadratic in $\beta$ occurs at $(5u-1)/2\in[0,1]$.
\end{proof}

\subsection{The two pencil models}\label{sub:models}

By~\cite[Theorem~3.2 and Propositions~5.1,~5.3]{CMZ}, $X$ is obtained from a surface $Y$ by resolving the base points of a pencil without fixed components. Its general member is smooth on $Y$. Write $D_Y$ for the member class, and $\pi\colon X\to Y$ for the resolution. All centres are simple, possibly infinitely near. On a Hirzebruch surface $\mathbb F_n$ we use a ruling fibre $\Gamma$ and a section $\Delta$ with
$\Gamma^2=0$, $\Delta\cdot\Gamma=1$ and $\Delta^2=-n$. The two cases are
\begin{align}
 K_X^2=2-3g:\quad &Y=\mathbb F_n,\quad
 D_Y=3\Delta+\bigl((g+3n)/2+1\bigr)\Gamma,\quad 3n\le g+2,
 \label{eq:scroll}\\
 K_X^2=3-3g:\quad &D_Y=-2K_Y,\quad g\le10 .
 \label{eq:dp}
\end{align}
In~\eqref{eq:dp} we have $Y=\mathbb P^2$ for $g=10$ and $Y=\mathbb F_0,\mathbb F_1$ or $\mathbb F_2$ for $g=9$. The general fibre in~\eqref{eq:scroll} is trigonal, meaning that the ruling induces a morphism of degree three to $\Pone$.

Let $M=D_Y^2$ be the number of blowups, since each lowers the square by one and $F^2=0$. A proper base point means a point on $Y$ itself. Above each such point the centres form a single sequence along the strict transform of a smooth general member. This transform meets the newest exceptional curve once transversely. If blown up there it becomes disjoint from the preceding exceptional curve. A sequence of length $m$ thus leaves a chain of $m-1$ vertical $(-2)$-curves and one final $(-1)$-section. The intersections with $F$ are respectively zero and one, by the same description.

Write $g_{\rm geom}(T)$ for the genus of the normalization of a component $T$. Summing over all components of the five singular fibres on $X$ gives
\begin{equation}\label{eq:sumcomp}
 \sum_T(1-g_{\rm geom}(T))=\eul_f-5(g-1),\qquad
 \eul_f=4g+8-K_X^2 .
\end{equation}
Indeed the normalization sequence of each fibre gives the first formula, and the second follows from Noether's formula as $X$ is rational. This is the count in~\cite[Lemma~4.1]{CMZ}.

\begin{proposition}\label{prop:scroll}
Case~\eqref{eq:scroll} cannot occur.
\end{proposition}

\begin{proof}
Assume~\eqref{eq:scroll}. We will give certain components of the five singular fibres a larger coefficient than the others in Langer's inequality. The components we use come from ruling fibres that meet only proper base points with no infinitely near successors.

\emph{Counting the curves.}
Here $M=3g+6$. Since every blowup centre is simple,
\[
 K_X+F\sim\pi^*(K_Y+D_Y),\qquad
 K_Y+D_Y\sim\Delta+\bigl((g+n)/2-1\bigr)\Gamma .
\]
The latter class is ample since $(g+n)/2-1>n$. Every vertical $(-2)$-curve is therefore exceptional, since it has intersection zero with $K_X+F$. Put
\[
 J=\{x\in\mathcal N\mid\mu_x>0\},\quad j=|J|,\quad
 \ell=\sum_{x\in J}\mu_x,\qquad w=\sum_{x\in J}\frac{\mu_x}{\mu_x+1}.
\]
The $j$ chains correspond bijectively to proper base points with an infinitely near successor. There are $M-\ell$ proper base points in all. Use the exceptional sections over the remaining $M-\ell-j$ points to form $E$ as in Proposition~\ref{prop:weighted}. They are mutually disjoint and avoid the chains. Since $\eul_f=7g+6$ and each chain of length $\mu_x$ contributes $\mu_x+1-1/(\mu_x+1)$ to $\eul_f-r_f$, we have
\begin{equation}\label{eq:counts}
 p=3g+6-\ell-j,\qquad r_f=7g+6-\ell-w.
\end{equation}

Let $t$ count the ruling fibres contained in the five singular members on $Y$. Each occurs once by semistability, and no two members share a component. The intersection of each such ruling fibre with the moving class starts at three and ends at zero. It drops by one at each centre on the successive strict transforms of the ruling fibre, so there are exactly three such centres. Distinct ruling fibres are disjoint, so $3t\le M$. In each member the components of positive ruling degree have degrees summing to three. Besides the $\ell$ vertical exceptional curves and the transforms of the $t$ ruling fibres there are thus at most $15$ components in all. Equation~\eqref{eq:sumcomp} gives $2g+11\le\ell+t+15$. We have proved
\begin{equation}\label{eq:loss}
 t\le g+2,\qquad \ell+t\ge 2g-4.
\end{equation}

\emph{Changing the boundary.}
Discard from the $t$ ruling fibres those passing through any of the $j$ proper base points with an infinitely near successor. Each such point belongs to at most one ruling fibre, so the number $k$ retained satisfies $k\ge t-j$. Let $H$ be the sum of the strict transforms of the retained fibres. Each such transform $L$ is a smooth rational curve. Its three centres are distinct proper points, so $L^2=-3$ and it meets three of the chosen sections transversely, once each. It meets no other exceptional curve, so it misses all the contracted chains. We identify $H$ and its components with their images in the smooth locus of $Z$.

If $L$ lies in $Z_\tau$, then $L\cdot(Z_\tau-L)=-L^2=3$. Thus $L$ meets the rest of its fibre in three distinct nodes. These differ from the three section intersections, since sections meet fibres at smooth points. The components of $H$ are pairwise disjoint, even on $Z$.

Take
\[
 D_0=\tfrac23B+\tfrac14E,\qquad D_1=D_0+\tfrac5{24}H.
\]
In $D_1$ the coefficient of each $L$ is $7/8$. The boundary still has normal crossings near $H$, and it is unchanged near the singular points of $Z$. Thus $(Z,D_1)$ is log canonical. The added divisor is effective and $\mathbb Q$-Cartier. Thus $K_Z+D_1$ still has an effective multiple up to linear equivalence, and Langer's inequality~\cite[Theorem~0.1]{Langer} gives $\Phi(D_1)\ge0$.

We compute the change for a single $L$. By adjunction $K_Z\cdot L=1$, while $B\cdot L=0$ and $E\cdot L=3$. Hence $(K_Z+D_0)\cdot L=7/4$. Raising the coefficient by a rational $0\le\varepsilon\le1/3$ decreases the Euler weight along $L$ by $\varepsilon$ times the weight of the other branches. Off its six intersection points $L$ has Euler characteristic $2-6$. At the three nodes the other branch has weight $1/3$, and at the three section intersections it has weight $3/4$. Consequently
\begin{align*}
 \eul_{\rm orb}(Z,D_0+\varepsilon L)-\eul_{\rm orb}(Z,D_0)
 &= -\varepsilon\bigl(2-6+3\cdot\tfrac13+3\cdot\tfrac34\bigr)
  =\tfrac34\varepsilon,\\
 (K_Z+D_0+\varepsilon L)^2-(K_Z+D_0)^2
 &=\tfrac72\varepsilon-3\varepsilon^2 .
\end{align*}
The change in $\Phi$ is $3\varepsilon^2-\tfrac54\varepsilon$, minimized at $\varepsilon=5/24$. This gives $-25/192$ per component, and the changes add by disjointness.

Finally~\eqref{eq:phi} at $u=1/3$, $\beta=1/4$ gives
\[
 \Phi(D_0)=\tfrac13r_f-K_X^2-\tfrac83(2g-2)-\tfrac5{48}p .
\]
Substitute~\eqref{eq:counts} and use $w\ge j/2$, $k\ge t-j$ and $j\le\ell$ to obtain
\begin{align*}
 0\le192\Phi(D_1)
 &=904-60g-44\ell+20j-64w-25k\\
 &\le904-60g-44\ell+13j-25t\\
 &\le904-60g-31(\ell+t)+6t\\
 &\le1040-116g .
\end{align*}
The last line uses $-31(\ell+t)+6t\le-31(2g-4)+6(g+2)$ by~\eqref{eq:loss}. Since $g\ge9$, the right hand side is at most $-4$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:plane}
In case~\eqref{eq:dp} we have $g=9$, the fibration is stable and all $32$ base points are distinct proper points.
\end{proposition}

\begin{proof}
Taking $u=1/5$ in~\eqref{eq:weighted} gives $3r_f\ge25(g-1)$. Since $\eul_f=7g+5$ we obtain $\eul_f-r_f\le4(10-g)/3\le4/3$. A chain of positive length contributes at least $3/2$. Thus there are no vertical $(-2)$-curves, in agreement with~\cite[Lemma~3.4]{CMZ}. It follows that the fibration is stable and all $D_Y^2=4(g-1)$ base points are distinct proper points. Two generators have intersection multiplicity one at each base point. Their differentials are independent, so every member is smooth there.

If $g=10$, the pencil consists of plane sextics. By~\eqref{eq:sumcomp} the sum of $1-g_{\rm geom}(T)$ is $30$. There are no vertical exceptional components, and each singular member has at most six components. Hence all five are unions of six distinct lines. Any two lines from different members meet at one of the $36$ base points, through which exactly one line from each member passes. The five disjoint sets of lines form an embedded $5$-net of order six. This contradicts the characteristic-zero case of the theorem of Korchm\'aros, Nagy and Pace~\cite[Theorem~5.2]{KNP}. This excludes the possibility discussed in~\cite[Remark~5.5]{CMZ}.
\end{proof}

\newpage
\subsection{Completion of the genus bound}

We now drop the additional assumptions of Sections~\ref{sub:weighted} and~\ref{sub:models}.

\begin{proof}[Proof of Theorem~\ref{thm:tan}]
Suppose $s=5$. If $\delta>0$, Lemma~\ref{lem:reduction} gives rationality and, for $g\ge4$, nonhyperellipticity. If also $g\ge9$, Proposition~\ref{prop:scroll} excludes~\eqref{eq:scroll}, so Proposition~\ref{prop:plane} gives $g=9$ and stability. In the remaining case $\delta=0$, Lemma~\ref{lem:model} gives a reduced divisor $R$ with $r=2$, no vertical components and at most double points on every restriction $R_t$. The integer $N=2g+2-4h$ is positive and even, and it is at least six if $h=0$. Theorem~\ref{thm:branch} applies with $S=S_f$, since $R_t$ is reduced for $t\notin S_f$. Equation~\eqref{eq:total} gives
\begin{equation}\label{eq:decisive}
 4(N+2h-2)\le3N,\qquad\text{hence}\qquad N\le8(1-h).
\end{equation}
As $N>0$, this forces $h=0$. Hence $C\simeq\Pone$, and Corollary~\ref{cor:quotient} gives $g\le3$.

It remains to prove that $X$ is rational in this case. Otherwise~\cite[Corollary~2.2]{TTZ} would give a dominant rational map $\eta\colon X\dashrightarrow C_0$ to a smooth projective curve of positive genus. The valuative criterion for properness extends $\eta$ over every codimension-one point of the smooth surface $X$, so its indeterminacy locus is finite. There is a nonempty open subset $U_1\subset C$ over which every fibre of $\varphi$ is a smooth rational curve and $\eta$ is defined everywhere. By Riemann--Hurwitz, $\eta$ is constant on each of these fibres.

The image of $(\varphi,\eta)$ over $U_1$ is closed in $U_1\times C_0$ because $\varphi$ is proper and $C_0$ is separated. With its reduced structure this image is an integral curve projecting bijectively on closed points to $U_1$. In characteristic zero the projection is therefore birational. Its rational inverse followed by the second projection gives a nonconstant rational map $C\dashrightarrow C_0$. This extends to a morphism, contradicting Riemann--Hurwitz since $C\simeq\Pone$.

This settles all cases with $s=5$. Tan's lower bound $s\ge5$ from~\cite[Theorem~1]{Tan} now gives $s\ge6$ for $g\ge10$.
\end{proof}

We return to arbitrary $s$ for the following consequence. The relative dualizing line bundle is $\omega_{X/\Pone}=\OO_X(K_f)$. Its direct image $f_*\omega_{X/\Pone}$ is torsion-free on the smooth base, hence locally free, of rank $g$ by restriction to the generic fibre. Write $\lambda=\deg\det(f_*\omega_{X/\Pone})$ for the Hodge degree.

\begin{corollary}\label{cor:hyp}
Under the hypotheses of Theorem~\ref{thm:tan}, suppose $X$ is rational and the general fibre is hyperelliptic. Then
\[
 4\lambda\le(g+1)(s-2).
\]
In particular, $s=5$ implies $g\le3$.
\end{corollary}

\begin{proof}
By~\cite[Section~1, p.~3]{TTZ}, $\lambda=\chi(\OO_X)+g-1=g$ since $X$ is rational. For $s\ge6$ we have $4g<4(g+1)\le(g+1)(s-2)$. By Tan's bound the only remaining possibility is $s=5$. Theorem~\ref{thm:tan} then excludes $g\ge4$ by hyperellipticity. This gives $g\le3$, equivalently $4g\le3(g+1)$.
\end{proof}

\section{The extremal fibration in genus nine}\label{sec:nine}

We construct the pencil in Theorem~\ref{thm:stable} and recover it from the configuration of its base points.

\subsection{Construction}

Let $a,b$ be the distinct roots of $z^2-z+1=0$. Using the degree-four map from Example~\ref{ex:sharp}, put
\begin{equation}\label{eq:W}
 v(x)=\frac{(x^2+1)^2}{4x^2},\qquad W(x)=\frac{v(x)-a}{v(x)-b}.
\end{equation}
The critical values of $W$ are $a/b,b/a,1$, precisely the three cube roots of unity. Over each lie two points of index two. Let $A=W^{-1}(0)$ and $B=W^{-1}(\infty)$, disjoint sets of four points each. On $\Pone_x\times\Pone_y$ consider the pencil
\begin{equation}\label{eq:pencil}
 W(x)=tW(y),\qquad t\in\Pone .
\end{equation}
We clear denominators, so if $W=P/Q$ in coprime binary quartics, the two generators are $P(x)Q(y)$ and $Q(x)P(y)$. Bidegree $(c,d)$ denotes degree $c$ in $x$ and $d$ in $y$.

\begin{proposition}\label{prop:example}
Blowing up the $32$ base points of~\eqref{eq:pencil} gives a non-isotrivial stable fibration of genus nine. Its singular fibres have $16$ nodes each at $0,\infty$ and $12$ nodes each at the three cube roots of unity.
\end{proposition}

\begin{proof}
The base set is $(A\times A)\cup(B\times B)$. The two generators are local parameters up to units at each base point. One blowup there resolves the pencil and gives a section. Every member is smooth at those points, so its strict transform is isomorphic to it. The fibration has connected fibres by Stein factorization, since the finite map from the intermediate integral curve to $\Pone$ has a section.

At zero the member consists of the four lines $x\in A$ and the four lines $y\in B$. At infinity the roles of $A$ and $B$ are reversed. In either case there are $16$ transverse intersections. For $t\ne0,\infty$ a singularity off the base locus requires $x,y$ both critical for $W$, with critical values in ratio $t$. Thus $t^3=1$. For each such $t$ there are $3\cdot2\cdot2=12$ singular points. Each is a node since both maps have local degree two, giving a local equation $u^2=w^2$ in suitable parameters. In particular a general member is smooth, of genus $(4-1)(4-1)=9$ by adjunction.

To see the components, let $G$ be the Klein four group of maps $z\mapsto z,-z,1/z,-1/z$. For $L(y)=(y+\mathrm i)/(y-\mathrm i)$, Example~\ref{ex:sharp} gives $v\circ L=\alpha^{-1}\circ v$ with $\alpha(z)=1/(1-z)$. The map $\alpha$ has order three and fixes $a,b$ individually. Hence $W\circ L=\xi W$ for a primitive cube root $\xi$ of unity. At $t=\xi^j$, $j=0,1,2$, the four graphs
\[
 x=\gamma(L^j(y)),\qquad \gamma\in G,
\]
are distinct and account for the entire bidegree $(4,4)$. Each meets each of the other three twice, and the nodal calculation shows that its six attaching points are distinct. Each line in the other two singular members has four attaching points. This proves stability and relative minimality. The total node count is $2\cdot16+3\cdot12=68$, as in~\eqref{eq:sumcomp} with $K_X^2=8-32=-24$.

The morphism is flat since its integral source dominates the smooth base curve. If all smooth members were isomorphic to a fixed curve, the relative isomorphism space from its constant family to this stable family would have image containing all closed points of $\Pone\setminus S_f$. The image is closed, since the isomorphism space is a base change of the proper diagonal of the stack of stable curves~\cite[Tag 0E9A]{Stacks}. This contradicts the singular member at zero.
\end{proof}

\subsection{Recovery from the base points}

\begin{proposition}\label{prop:unique}
Every non-isotrivial stable fibration of genus nine over $\Pone$ with five singular fibres is isomorphic, up to a change of base coordinate, to the resolution of~\eqref{eq:pencil}.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:tan} the surface is rational and the general fibre is nonhyperelliptic. Proposition~\ref{prop:scroll} leaves only~\eqref{eq:dp}, where Proposition~\ref{prop:plane} gives $32$ distinct simple base points. The case $Y=\mathbb F_2$ cannot occur. Indeed $D_Y\cdot\Delta=0$, so a general member misses $\Delta$ and there is no base point there. The strict transform of $\Delta$ would be a vertical $(-2)$-curve.

For either remaining $Y=\mathbb F_n$ we have $D_Y=4\Delta+(2n+4)\Gamma$. Fix the ruling and count all its fibres contained in the five singular members. There are at most eight, since each contains four base points and they are pairwise disjoint. In fact, the moving class meets such a ruling fibre four times before the blowups and zero times afterwards. At most four other components occur in any member, since the positive ruling degrees sum to four. By~\eqref{eq:sumcomp} we must have equality in
\[
 28=\sum_T(1-g_{\rm geom}(T))\le8+5\cdot4.
\]
Thus eight ruling fibres account for every base point, and in every singular member the remaining components are four sections.

For each of these sections $C$, the number of base points on it equals $D_Y\cdot C$ since its strict transform is vertical for the pencil. It meets each of the eight ruling fibres once, so $D_Y\cdot C\le8$. On $\mathbb F_1$ write $C\sim\Delta+k\Gamma$. Then $D_Y\cdot C=2C^2+4=4k+2$, whence $k\le1$. The four sections in any member leave at least two ruling fibres to reach $4\Delta+6\Gamma$. Five members would require at least ten, an impossibility.

On $\mathbb F_0=\Pone\times\Pone$ apply the same count to both rulings. In each direction eight lines cover all base points. Every component other than a ruling line has degree one over both factors, hence is the graph of a projectivity. Each graph contains eight base points and so meets every one of the eight lines of either ruling at a base point. A graph and a line cannot belong to the same member, since that member would then be singular at a base point. Exactly two members therefore consist of four lines of each ruling, and each of the remaining three consists of four graphs.

Label the lines of the first member by $x\in A$, $y\in D$ and those of the second by $x\in B$, $y\in C$, where the four sets have size four and $A\cap B=C\cap D=\varnothing$. The base set is $(A\times C)\cup(B\times D)$. Every graph $y=\phi(x)$ sends $A$ onto $C$ and $B$ onto $D$. Use one such graph to identify the two projective lines, so $C=A$ and $D=B$. The twelve distinct projectivities now belong to the group $H$ preserving $A$ and $B$ separately.

The action of $H$ on $A$ is faithful, since a projectivity fixing three points is the identity. It cannot give the full symmetric group $S_4$. Otherwise the cross-ratio $\lambda$ of an ordering of $A$ would be equal to both $1-\lambda$ and $1/\lambda$, which is impossible. Hence $H$ has order twelve and acts as the alternating group $A_4$, the unique index-two subgroup. The action on $B$ is faithful for the same reason. Its normal Klein four subgroup acts freely on both sets, since its nonidentity elements are double transpositions.

In a common coordinate on the two lines this subgroup is $G$. Indeed make one involution $x\mapsto-x$ by putting its two fixed points at zero and infinity. A different commuting involution must exchange these points and has form $x\mapsto c/x$, which becomes $1/x$ after rescaling. The map $v$ of~\eqref{eq:W} is the quotient by $G$, as it is invariant of degree four. Both $A$ and $B$ are full $G$-orbits, so their images under $v$ are two distinct points. The group $H/G$ acts faithfully on the quotient line because the deck group is exactly $G$. It cycles the three branch values $0,1,\infty$ and fixes the images of $A$ and $B$ individually. Its generator is therefore $\alpha$ or $\alpha^{-1}$, with fixed points $a,b$. After interchanging $a,b$ if necessary, $A=v^{-1}(a)$ and $B=v^{-1}(b)$. The two members made up of lines are exactly the zero and infinity members of~\eqref{eq:pencil}. They determine the pencil, and blowing up its simple base points recovers the fibration.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Proposition~\ref{prop:example} gives existence. Conversely, let $f$ be a non-isotrivial relatively minimal semistable fibration of genus nine over $\Pone$ with five singular fibres. By Theorem~\ref{thm:tan}, $X$ is rational and the general fibre is nonhyperelliptic. Proposition~\ref{prop:scroll} excludes~\eqref{eq:scroll}, and Proposition~\ref{prop:plane} gives stability in~\eqref{eq:dp}. Proposition~\ref{prop:unique} now identifies $f$ with the resolution of~\eqref{eq:pencil} up to a change of base coordinate.
\end{proof}

\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\clearpage
\pdfbookmark[1]{References}{refs}

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}